\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counterexamples to the spectral Chvatal conjecture H},
 pdfauthor={David LaPierre},pdfsubject={Version 2, 13 December 2026},
 pdfkeywords={hereditary families, disjointness graphs, weighted Hoffman, Lovasz theta}}
\allowdisplaybreaks[1]
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\itshape Spectral Chv\'atal conjecture H\hfil
    \normalfont\small David LaPierre}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\small\thepage\hfil}%
  \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\DeclareMathOperator{\tr}{tr}
\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}

\newcommand{\one}{\mathbf 1}
\newcommand{\ind}{\mathbf 1}
\title{Counterexamples to the spectral Chv\'atal conjecture H}
\author{David LaPierre\\
\small ORCID \href{https://orcid.org/0009-0008-7307-922X}{0009-0008-7307-922X}}

\date{Version 2 \(\cdot\) 13 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Ellis, Filmus and Friedgut conjectured that the optimized weighted
Hoffman bound equals the largest star size for the disjointness graph
of every finite hereditary family. We give two counterexamples on 21
ground elements. For the first, Lean verifies a rational Lov\'asz theta
certificate and a weighted Hoffman gap greater than $0.27$. The other admits an entrywise
nonnegative certificate, so Schrijver's $\vartheta'$ also fails to be
tight. An exact enumeration excludes counterexamples on at most seven
elements. Both minimum ground sizes therefore lie between 8 and 21.

A separate 22-point construction shows that the gap persists when
many lower layers are complete. For every $1\le r\le n-22$ we construct
a downset containing all sets of size at most $r$ and no set larger
than $r+21$, with a rational $\vartheta'$ certificate of rank at most
40. Thus $r=\lfloor\alpha n\rfloor$ is possible for every fixed
$0<\alpha<1$ and all sufficiently large $n$. A second construction
omits only $1\,303\,170$ sets from the full Boolean lattice for each
$n\ge22$.
\end{abstract}

\section{The two spectral bounds}\label{sec:intro}
A \emph{downset} $\F\subseteq 2^{[n]}$ contains every subset of each of
its members, which we call faces. Assume it has a nonempty face. Write
$s_i=|\{F\in\F:i\in F\}|$ for a star size and $t=t(\F)=\max_i s_i$.
The graph $G_+(\F)$ has the nonempty faces as vertices, with disjoint
faces adjacent. Chv\'atal asked whether a largest star
always has maximum size among intersecting subfamilies \cite{chvatal}.
The theorem of Chang, Liu and Liu \cite{cll} and of
Ellis, Filmus and Friedgut \cite{eff} gives $\alpha(G_+(\F))=t$.
Keevash proved Kahn's stronger flow conjecture \cite{keevash}.

Can one recover this equality by optimizing a spectral bound?
Conjecture H of \cite[Section~5]{eff} proposes the weighted Hoffman
bound. Optimizing it gives Lov\'asz's number \cite{lovasz}.
With $J$ the all-ones matrix and $\langle\cdot,\cdot\rangle$ the trace
inner product on real symmetric matrices, this number is
\[
 \vartheta(G)=\max\{\langle J,W\rangle: W\succeq0,\ \tr W=1,\
 W_{uv}=0\text{ for }uv\in E(G)\}.
\]
Requiring $W$ to be entrywise nonnegative gives Schrijver's
$\vartheta'$ \cite{schrijver}. A normalized outer product of a largest
star indicator witnesses $t\le\vartheta'\le\vartheta$.
Write $n_H$ and $n_{+}$ for the least numbers of ground elements
admitting $\vartheta>t$ and $\vartheta'>t$, respectively.

\begin{theorem}\label{thm:small}
We have $8\le n_H\le n_{+}\le21$. The following rational certificates
give strict lower bounds on the indicated objectives. Face counts
include the empty set. Each disjointness graph has one fewer vertex.
\begin{center}\normalfont\small
\begin{tabular}{rrrrl}
\toprule
Ground size & Faces & Largest star & Score excess & Bound\\
\midrule
21 & $816\,274$ & $342\,601$ & $>27/100$ & $\vartheta$\\
21 & $1\,372\,690$ & $620\,809$ & $>439/10^9$ & $\vartheta'$\\
22 & $1\,303\,170$ & $520\,513$ & $>23/100$ & $\vartheta'$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

The two 21-point rows describe different families. The first has a
larger margin and fewer vertices. Its displayed Gram matrix has negative
entries. The second certifies both strict inequalities with one matrix.
The exact minimum ground sizes and the theta optima of these examples remain undetermined.

\paragraph{How dense can a counterexample be?}
The 22-point example has a short proof and gives more than a single
exception. Theorem~\ref{thm:near} shows that for every
$1\le r\le n-22$ a family on $[n]$ can satisfy
\[
 \{F:|F|\le r\}\subseteq\F\subseteq\{F:|F|\le r+21\},
 \qquad \vartheta'(G_+(\F))-t(\F)>\frac{23}{100}\binom{n-22}{r}.
\]
The certificate has rank at most 40. Thus every restriction to at most
$r$ points can be a full power set while the spectral bound fails on
the whole family. Corollary~\ref{cor:almostfull} gives a second example
containing every set through size $n-19$ and missing a constant number
of sets, independent of $n$.

\paragraph{Outline and related work.}
Section~\ref{sec:geometry} gives the 22-point construction.
Section~\ref{sec:prime} reduces the ground size to 21 and gives
examples containing all pairs for every $n\ge21$.
Section~\ref{sec:lower} proves the lower bound and
Section~\ref{sec:density} proves the density result.
Appendix~\ref{app:balance} shows that all stars can be equal.
The separate inertia conjecture, Conjecture I of \cite{eff}, remains
outside these conclusions. Peng and Wu \cite{pw} give two infinite
families with a tight inertia bound and a $\vartheta'$ gap that is a
fixed positive proportion of the largest star.

\paragraph{The loop convention.}
We include a derivation of the equivalence in
\cite[Section~5]{eff} to fix the normalization used in the lower bound.
In Conjecture H the empty face is a universal vertex with a loop.
Let $d=|\F|$ and extend any feasible $W$ by a zero row and column there.
For a symmetric $H$ supported on disjoint pairs with $H\one=\one$,
put $s=-\lambda_{\min}(H)\ge0$, using a nonempty vertex's zero diagonal.
Splitting off the constant vector gives
$H+sI-(1+s)J/d\succeq0$. Pairing with $W$ yields
$\langle J,W\rangle\le ds/(1+s)$, since $\langle H,W\rangle=0$.

Conversely, if $z=\vartheta(G_+)$, semidefinite duality gives a slack
$C=zI-J+Y\succeq0$ on the nonempty faces, with $Y$ supported on disjoint
pairs. The normalized identity is strictly feasible in the primal.
Extend $C$ to $\widetilde C$ by adding to its Gram system the negative
sum of the existing vectors at the empty face. Then
$\widetilde C\one=0$. Since $z\le d-1$,
\[
 H=\frac{\widetilde C-zI+J}{d-z}
\]
is admissible and $\lambda_{\min}(H)\ge-z/(d-z)$. The optimized
weighted Hoffman bound is therefore exactly $z$. In particular the
enumeration for ordinary theta applies to Conjecture H itself.

\section{Projection and incidence}\label{sec:geometry}
Let $P_F$ be orthogonal projections in dimension $d$ with
orthogonal ranges on disjoint faces and $P_\varnothing=0$. Write
$K=\sum_{F\in\F}P_F$. The projection packing theorem of Ellis, Filmus
and Friedgut \cite[Theorem~3]{eff} gives $\tr(K)/d\le t$. This bounds
the average eigenvalue of $K$. Our examples exhibit a direction $h$
in which the Rayleigh quotient exceeds $t$.

Give each face $F$ a set of active coordinates $A_F$, with
$A_\varnothing=\varnothing$ and disjoint faces having disjoint active sets. Write $E_F$ for their coordinate
span in a diagonal metric $\langle x,y\rangle_w=\sum_j w_jx_jy_j$,
$w_j>0$. Fix a vector $h$ (the handle) and put $\mathbf d=\one$.
An old block of $v$ ground elements determines a rank $i$ for each
face. Choose an integer $0\le f<v/2$ and project $h$ onto
\begin{equation}\label{eq:spaces}
 L_F=
 \begin{cases}
 E_F\cap \mathbf d^\perp & i\le f,\\
 E_F & f<i<v-f,\\
 E_F+\mathbb R \mathbf d & i\ge v-f .
 \end{cases}
\end{equation}
Call the rows low, middle and high, respectively. If a high row is
disjoint from another row, the latter is low. Thus disjoint faces
have orthogonal spaces in every case. For $x_F=P_{L_F}h$, put
$T=\sum_F\|x_F\|_w^2$ and $H_0=\|h\|_w^2$. Assuming $T>0$, we have
\begin{equation}\label{eq:handle}
 \frac{\|\sum_F x_F\|_w^2}{T}
 \ge \frac{\langle h,\sum_F x_F\rangle_w^2}{H_0 T}
 =\frac{T}{H_0}.
\end{equation}
Normalizing the Gram matrix by $T$ therefore gives a theta certificate.
For $P_F=P_{L_F}$, the quantity $T/H_0$ is the Rayleigh quotient
$\langle h,Kh\rangle_w/\langle h,h\rangle_w$.
Conversely, given feasible Gram rows $v_F$ with sum $v\ne0$, take
$P_F$ onto their individual spans and $h=v/\|v\|$. Then
$\|v\|\le\sum_F\|v_F\|\|P_Fh\|\le(\sum_F\|P_Fh\|^2)^{1/2}$.
Thus maximizing the top eigenvalue over all such projection systems
gives ordinary theta.

Here are formulas for checking the arithmetic. For a coordinate set
$A$ let $w(A)=\sum_{j\in A}w_j$, $b(A)=\sum_{j\in A}w_jh_j$,
$c(A)=b(A)/w(A)$ and $e(A)=\sum_{j\in A}w_jh_j^2$.
A quotient with zero denominator in these formulas is zero. With
$A=A_F$ the projection values and squared norms are
\begin{center}
\begin{tabular}{lccc}
\toprule
Row & On $A$ & Off $A$ & Squared norm\\
\midrule
Low & $h_j-c(A)$ & $0$ & $e(A)-b(A)^2/w(A)$\\
Middle & $h_j$ & $0$ & $e(A)$\\
High & $h_j$ & $c(A^c)$ & $e(A)+b(A^c)^2/w(A^c)$\\
\bottomrule
\end{tabular}
\end{center}
The last line follows by choosing a single constant for the inactive
coordinates and matching the active coordinates exactly. For rational
$h,w$ the Gram entries are rational.

Let $d_j$ count how many faces activate coordinate $j$. Summing the
last column and using $\sum_F e(A_F)=\sum_jd_jw_jh_j^2$ gives
\begin{equation}\label{eq:gain}
 T-tH_0=
 \sum_{\rm high}\frac{b(A_F^c)^2}{w(A_F^c)}
 -\sum_{\rm low}\frac{b(A_F)^2}{w(A_F)}
 -\sum_j(t-d_j)w_jh_j^2 .
\end{equation}
The first term measures the gain from enlarging the high spaces.
The second measures the cost of restricting the low spaces. Nearly
equal activation counts keep the third term small.

\begin{proposition}[Incidence correction]\label{prop:repair}
For a positive semidefinite matrix $G$ vanishing on disjoint pairs put
$\Phi_t(G)=\langle J,G\rangle-t\tr G$. Appending membership coordinates
of weights $\rho_i\ge0$ preserves these conditions and changes $\Phi_t$ by
\[
                  -\sum_i\rho_i s_i(t-s_i).
\]
If all stars have size $t$, then $\vartheta>t$ if and only if
$\vartheta'>t$.
\end{proposition}
\begin{proof}
The column $\ind_{i\in F}$ has squared norm $s_i$ and column sum $s_i$.
This proves the formula. Every negative entry indexes two faces with at
least one common point. In the equal-star case a sufficiently large
common weight makes all entries nonnegative while preserving
$\Phi_t(G)>0$. Normalize by the new trace.
\end{proof}

\subsection{Four special points}
Let $Z$ have four elements. Alongside their four ordinary membership
coordinates use four more, activating the subset
\[
 V(B)=
 \begin{cases}
 \varnothing& |B|\le1,\\
 B& |B|=2,\\
 Z& |B|\ge3
 \end{cases}
 \quad\text{when the special part is }B=F\cap Z .
\]
The two copies have separate coordinates. Disjoint $B,B'$ give disjoint
$V(B),V(B')$. Of the fourteen nonempty proper subsets, seven activate
each particular coordinate in either copy. The point of the second copy
is the identity
\[
               -\tfrac12|B|+\tfrac14|V(B)|=-\tfrac12
                      \qquad(0<|B|<4).
\]
It allows the same contribution to $b(A)$ on all three special ranks,
while the metric remains positive.

In each of the next three constructions choose a downset $P$ on the
$n-4$ nonspecial points. Take every nonspecial set when $B=\varnothing$,
exactly the sets in $P$ when $0<|B|<4$, and none when $B=Z$. Then
\begin{equation}\label{eq:fibres}
 |\F|=2^{n-4}+14|P|,\quad
 s_z=7|P|\ (z\in Z),\quad s_i=2^{n-5}+14s_i(P)\ (i\notin Z).
\end{equation}
When specifying cyclic orbits we encode a subset by $\sum_{i\in F}2^i$
using labels starting at zero, and order orbits by their least mask.

\subsection{A short nonnegative example on 22 points}\label{sec:short}
Take 16 old and two passive points outside $Z$. In $P$ allow old
rank $i\le7$ and at most one passive point. For one fixed passive
singleton omit the first 290 cyclic orbits of old seven-sets.
These deletions affect only maximal faces of $P$. As $\gcd(16,7)=1$,
all 715 orbits have length 16, each contributing seven incidences
per old point. Before the deletions a special star exceeds an old
star by $4\,063$. Each deleted orbit reduces the former by $7\cdot16$
and the latter by $14\cdot7$. Thus 290 deletions leave a difference
of just three. This gives $|P|=74\,359$. By \eqref{eq:fibres}, the old
stars have size $s=520\,510$, the passive stars have sizes
$499\,734$ and $434\,774$, and the special stars attain $t=520\,513$.

Use \eqref{eq:spaces} with $f=7$. In block order old, special,
extra special, the per-coordinate data are
\[
    w=(78/16,49/200,1/200),\qquad
    h=(a,-100/49,50),\qquad a=16/1170 .
\]
Passive points have no coordinates. At old rank $i$ and special rank
$j$ the active counts are $(i,j,|V(B)|)$. For $j=0$ the multiplicity
is $4\binom{16}i$. For $j=1,2,3$ and $i\le7$ it is
$\binom4j(3\binom{16}i-4640\ind_{i=7})$. Using these multiplicities in
\eqref{eq:gain} gives, to six decimal places,
\[
 T/H_0-t\ \simeq\ 25.649708-25.412282-0.000809=0.236617.
\]
The exact rational sum gives $T/H_0>t+2366/10^4$.
The same multiplicities, weighted by the dimensions of the spaces in
\eqref{eq:spaces}, give the comparison
\[
 \frac{\tr K}{24}=\frac{5\,725\,621}{12}<520\,513
     <\frac{T}{H_0}\le\lambda_{\max}(K).
\]

\paragraph{Checking the signs.}
Append old membership coordinates of weight $\rho=1/150$ each.
Low rows with $j=0$ vanish. Otherwise $b(A)=i/15-1/2<0$,
so the active low coordinates have weak signs $+,-,+$ by block.
Indeed the weighted average is at least $-100/49$.
A middle row has only positive active old entries. Against a high row
a low row is orthogonal to its constant part, leaving a nonnegative
contribution on the old overlap.

For a high row of old rank $i$ the off-support constant is
\[
 c_i=\frac{(16-i)/15-1}{1+(78/16)(16-i)}<0,\qquad
         (16-i)|c_i|\le(i-8)/9.
\]
Check $i=9$ directly. For $i\ge10$ the left side is less than
$16/78<2/9$. Put $c_8=0$. Two rows of ranks $i,k\ge8$ share
$\ell\ge i+k-16$ old points. The negative terms come only from
old coordinates present in just one row. Their raw product is at least
\[
 \frac{78}{16}a\bigl(a\ell-(16-i)|c_i|-(16-k)|c_k|\bigr)
 \ge \frac{\ell}{15}(a-1/9)>-\ell/150
\]
when $\ell>0$, and is nonnegative when $\ell=0$.
The appended coordinates thus suffice. By \eqref{eq:handle} the score
after correction is at least
\[
       \frac{T^2/H_0+16\rho s^2}{T+16\rho s}>t+23/100 .
\]
The last inequality follows by inserting the rank sum for $T$ and the squared handle norm $H_0$. An independent check in \texttt{check\_projections.py}
also evaluates the corrected Gram by summing its columns.

\section{Two downsets on 21 points}\label{sec:prime}

\subsection{A signed certificate with a larger margin}\label{sec:signed}
Use 13 old points, four auxiliary points and $Z$. For nonspecial parts
$(I,U)$ write $i=|I|$, $u=|U|$. Let $P$ be the union of
\[
 \{i\le6,\ u\le2\},\quad \{i\le9,\ u=0\},\quad
 \{I\in\mathcal C,\ u=0\},
\]
where $\mathcal C$ consists of the first 13 cyclic orbits of old
ten-sets. Every proper subset of an added ten-set was already allowed.
All 22 orbits have length 13. Hence $|\mathcal C|=169$ and each old
point occurs 130 times. We obtain
\[
 |P|=11\sum_{i=0}^6\binom{13}i+\sum_{i=7}^9\binom{13}i+169
       =48\,943 .
\]
Its old and auxiliary star sizes are $19\,787$ and $16\,384$.
Equation~\eqref{eq:fibres} gives $816\,274$ faces and star sizes
$342\,554$, $294\,912$, $342\,601$, respectively on the old,
auxiliary and special blocks.

Take $f=6$. In block order old, auxiliary, special, extra special, use
\[
 w=(90/13,11/4,81/400,19/400),\qquad
 h=(23/2000,-7/2200,-994/405,494/95).
\]
Let $Q_{iuj}$ denote the squared norm in the projection table at counts
$(i,u,j,|V(B)|)$, $j=|B|$. To make the numerical comparison explicit,
let $p_{iu}$ count members of $P$ with ranks $(i,u)$, so
$p_{10,0}=169$ and all other allowed counts are
$\binom{13}i\binom4u$. Then
\[
 \frac{1}{H_0}\sum_{i=0}^{13}\sum_{u=0}^4
 \left[\binom{13}i\binom4u Q_{iu0}
       +p_{iu}\sum_{j=1}^3\binom4j Q_{iuj}\right]
 >342\,601+\frac{27}{100}.
\]
Here and below the companion programs compare fractions before rounding.
By \eqref{eq:handle} this proves the ordinary theta claim.

For two faces of ranks $(6,1,0)$ and $(0,1,1)$ sharing the auxiliary
point, the unnormalized product is $-544181679/85480780000$.
Incidence correction on that point would be expensive because its
star is small. We next arrange nearly equal stars on every point
used in the geometry.

\subsection{The nonnegative example}\label{sec:positive}
Let $O=\{0,\ldots,10\}$, $Y=\{y_0,y_1,y_2\}$ and $D=\{d_0,d_1\}$
be disjoint blocks. Add one passive point $p$ and the four special
points $Z$. For a nonspecial set let $I$ be its old part in $O$,
$M=O\setminus I$, and $i,j,k$ its sizes on $O,Y,D$.
First form a family on the 17 nonspecial points by the following rules.
\begin{itemize}
\item For $i\le5$, allow $j+k\le4$.
\item For $i\ge6$ and $k\le1$, allow $j=0$. Also allow $j\le2$
when $p$ is absent.
\item For $i\ge6$ and $k=2$, require $j=0$. Without $p$, allow
$i\le7$ or any of
\[
 M\cap\{0,1\}\ne\varnothing,\qquad
 \{2,3\}\subseteq M,\qquad M=\{4,5,6\}.
\]
With $p$, require $M$ to be one of
$\{0,1,2,3,4\}$, $\{0,1,5,6,7\}$,
$\{0,1,8,9,10\}$, $\{0,1,3,6,9\}$.
\end{itemize}
The last four choices occur at $i=6$. Removing an old point there
returns to the first rule. In the exceptional case $M=\{4,5,6\}$,
removing one old point gives $i=7$. The other downward steps follow
directly from the inequalities.

\paragraph{Balancing the stars.}
Delete 284 maximal sets with $p$ present, $i=5$ and $j+k=4$.
Here is a compact specification of the two lists of old parts.
Use nine-bit masks on $2,\ldots,10$, with point 2 least significant.
Let $\mathcal O(m)$ denote all cyclic left rotations of $m$ on nine bits.
For each list sort the resulting old sets by increasing eleven-bit mask
and start its index $r$ at zero.
\begin{enumerate}
\item For list $A$, adjoin $\{0,1\}$ to the sets in
$\bigcup_{m\in\{7,11,13,73\}}\mathcal O(m)$. At entry $r$, delete
the set with both $D$ points and $Y\setminus\{y_{r\bmod3}\}$.
\item For list $B$, take all five-subsets on the nine points except
the masks
\[
       62,\ 107,\ 143,\ 155,\ 199,\ 203,\ 279,\ 391,\ 403,\ 451 .
\]
Also include each of the following four-sets with either 0 or 1
adjoined, making two old sets per four-set,
\[
 \bigcup_{m\in\{15,23,27,29,39,43,45\}}\mathcal O(m)
          \ \cup\ \{204,408,305,99,198,396\}.
\]
At entry $r$, delete the set with all of $Y$ and just $d_{r\bmod2}$
in $D$.
\end{enumerate}
The lists have lengths 30 and 254. The combined old incidences are
\[
 (99,99,131,130,137,137,136,138,138,137,138).
\]
No allowed set at $i\ge6$ containing $p$ has four auxiliary points,
so these deletions preserve heredity. The resulting $P$ has $88\,687$
members. Its first sixteen stars have size $39\,662$ and the passive
star has size $34\,536$. Thus \eqref{eq:fibres} gives
\[
 |\F|=1\,372\,690,\qquad
 (s_{O},s_Y,s_D,s_p,s_Z)=(620\,804,620\,804,620\,804,549\,040,620\,809),
\]
where each block entry is a per-point count. This compact choice of
lists preserves the rank counts and degrees of the original construction.
The supplement also checks the original lists separately.

\paragraph{The rows.}
Use $f=5$ and six coordinate groups. The table specifies per-coordinate
metric weights $w_g$, products $w_gh_g$ and weights $R_g$ for an
additional copy of each physical group except the passive point.
All terminating decimals denote exact rationals.
\begin{center}\small
\begin{tabular}{lrrrr}
\toprule
Group & Size $N_g$ & $w_g$ & $w_gh_g$ & $10^6R_g$\\
\midrule
Old $2,\ldots,10$ &9& $66424/11000$ & $1068502/11000000$ & 10605\\
Old $0,1$ &2& $63707/11000$ & $1061726/11000000$ & 10496\\
$Y$ &3& $13545/3000$ & $-3807/300000$ &6875\\
$D$ &2& $7256/2000$ & $-292/20000$ &7330\\
$Z$ &4& $999760/4000000$ & $-497339/10^6$ &10000\\
Extra $V(B)$ &4& $240/4000000$ & $247339/10^6$ &0\\
\bottomrule
\end{tabular}
\end{center}
Start with the projection table. Only when $i=6$, $B=\varnothing$ and
$j+k\in\{0,5\}$ make the following changes in units of $10^{-7}$.
\begin{center}\small
\begin{tabular}{crrr}
\toprule
$j+k$ & Active old & Active auxiliary & All inactive\\
\midrule
0 & $-2721$ & $0$ & $+1889$\\
5 & $-1648$ & $-2741$ & $+3783$\\
\bottomrule
\end{tabular}
\end{center}
Leave the other rows unchanged. Append the membership coordinates of
weights $R_g$ above. Their active values are 1 except when $i=0$ and
$j+k=1$. In this case the unique auxiliary point gets the value in
the appropriate row and column below.
\begin{center}\small
\begin{tabular}{lrrrr}
\toprule
& $|B|=0$ & $|B|=1$ & $|B|=2$ & $|B|=3$\\
\midrule
$Y$ &1&1.1365&1.0841&1.0367\\
$D$ &1&1.1483&1.0823&1.0240\\
\bottomrule
\end{tabular}
\end{center}
These changes leave every high row constant off its active set in the
first six groups. The low rows in those groups still have weighted
sum zero. The appended coordinates vanish off their own stars.
Thus disjoint products remain zero. The resulting rational Gram $G$
is positive semidefinite and has rank at most $24+20=44$.

\paragraph{Finite verification.}
We detail the reduction to small sums so the tiny strict inequality
can be checked without numerical eigenvalues. Let $n_g$ be the number
of active entries in group $g$. The six counts specify a row type,
including the two adjustments above. Denote the common inactive value
by $o$, the active value in group $g$ by $o+\delta_g$, and the appended
active value by $r_g$ (zero if absent). For two rows use primes for
the second row and let $\ell_g$ count their common active coordinates.
The product is
\begin{equation}\label{eq:overlap}
 \sum_g w_g\bigl(N_goo'+n_g\delta_go'+n'_g\delta'_go\bigr)
  +\sum_g \ell_g\bigl(w_g\delta_g\delta'_g+R_gr_gr'_g\bigr).
\end{equation}
Minimize each of the first four overlap terms at an endpoint of
$[\max(0,n_g+n'_g-N_g),\min(n_g,n'_g)]$. This only enlarges the
set of possible overlaps. For the last two groups use the distinct
pairs $(|B\cap B'|,|V(B)\cap V(B')|)$ from the fifteen allowed
special masks at the prescribed ranks. The minimum is zero over
$1\,037\,686$ comparisons on unordered pairs of the $1\,164$ types,
including equal types.

For completeness, if a type occurs $m$ times and a particular
coordinate of group $g$ is active $a$ times in it, its contributions
to the two column sums are $mo+a\delta_g$ and $ar_g$. Its contribution
to the trace is
\[
 w_g\bigl((m-a)o^2+a(o+\delta_g)^2\bigr)+R_gar_g^2 .
\]
Enumerate the $2^{17}$ nonspecial masks, checking membership in $P$
and each one-point deletion. For every allowed special rank $b$ use
multiplicity $\binom4b$. In either special group the active frequency
within a type is $mn_g/4$ per coordinate. Keep the individual frequencies
in the first four groups. Square each final column sum, weight it
by the corresponding metric entry, and add to obtain $J_G=\langle J,G\rangle$.
The exact comparisons in \texttt{check\_21.py} give
\[
       \tr G>0,\qquad
       10^9(J_G-620\,809\tr G)>439\tr G.
\]
Consequently $G/\tr G$ proves the second row of Theorem~\ref{thm:small}.
The empty face contributes a zero row throughout.

\subsection{All larger ground sizes}\label{sec:larger}
\begin{corollary}
For every $n\ge21$ there is a $\vartheta'$ counterexample containing
all pairs, with maximum face size at most 18 and certificate rank at
most 44. For $n\ge24$ one can include all triples as well, with maximum
face size at most 19 and the same rank bound.
\end{corollary}
\begin{proof}
The nonnegative 21-point example contains all triples and has maximum
face size 17. Indeed each member of $P$ has size at most 14, and
all 17 nonspecial points occur together. The 22-point example contains all
pairs, has maximum face size 18 and uses at most $24+16$ coordinates.
For $k=n-21\ge2$ take the product of the 21-point example with the
empty set and $k$ fresh singletons. Repeat the Gram rows over the new
factor, dividing the Gram by $k+1$, and add all fresh pairs with zero
rows. With $m=1\,372\,690$ and $t=620\,809$, the fresh stars have size
$m+k-1<t(k+1)$, and the score is multiplied by $k+1$.

For $k\ge3$ instead take all fresh sets of size at most two, a factor
of size $M=1+k+\binom k2$, and add the fresh triples with zero rows.
Every mixed triple is already present. The fresh stars have size
$mk+\binom{k-1}2<tM$. Indeed $k/M\le3/7$ for $k\ge3$ and
$3m/7+1<t$. Repetition preserves rank in both constructions.
\end{proof}

\section{Excluding gaps through seven points}\label{sec:lower}
We prove the lower endpoint in Theorem~\ref{thm:small} by a finite
calculation. We first explain why a small list of upper certificates
suffices. The reductions apply to either relaxation separately.

\subsection{Reducing a possible counterexample}\label{sec:reduced}
Call a collection of pairwise disjoint nonempty faces a \emph{pack}.
Partition the vertices of a disjointness graph into blocks with upper
bounds $b_j$ for the chosen relaxation on their induced graphs. If the
trace on block $j$ is $\tau_j$, its Gram sum has norm at most
$\sqrt{b_j\tau_j}$. The triangle inequality followed by
Cauchy--Schwarz bounds the full score by $\sum_j b_j$. A pack has bound
one by orthogonality. We assign the empty graph bound zero.

On a fixed $n$-element ground set, allow unused labels. If a gap exists,
minimize $t$ among all gaps, then maximize $|\F|$ at this $t$.
Let $S=\{i:s_i=t\}$ and $U=[n]\setminus S$. In this order of choices
we have
\begin{enumerate}
\item $2^U\subseteq\F$, and in particular all labels are used.
Indeed a minimal missing subset of $U$ could be added with a zero
row without raising $t$.
\item No two complementary faces are present. Remove all such pairs
simultaneously. A surviving face cannot have a removed subset, since
the complement of the face would then also belong to $\F$. The result
is a downset. Each pair costs at most one in the spectral bound and
lowers every star by one. A pair containing the empty face has just
one graph vertex and obeys the same estimate. Any pair would contradict
minimality of $t$. In particular $S\notin\F$ since $U\in\F$.
\item No pack of maximal faces covers $S$. Deleting such a pack preserves
heredity, lowers $t$ by one and costs at most one in the bound.
\end{enumerate}

\subsection{A complete check through seven points}
\begin{theorem}\label{thm:seven}
On at most seven ground elements, $\vartheta=\vartheta'=t$.
\end{theorem}
\begin{proof}
It suffices to exclude an ordinary gap on seven labels, padding a
smaller ground set with unused labels before the extremal choices.
Distinguish a point of $S$ as the root. Write $A$ for the section
avoiding it and $B$ for its link. Both are downsets on the remaining
six labels. We have
\[
 B\subseteq A,\quad B\cap\{[6]\setminus X:X\in A\}=\varnothing,\qquad
 t=|B|,\qquad |\{X\in B:i\notin X\}|\ge s_i(A).
\]
Equality in the last comparison is exactly a tie at $i$.

Generate $A$ by starting at the empty family and adjoining one minimal
missing face at a time, identifying families under permutations at each
size. Removing a maximal face proves completeness by induction. For
canonical labeling, sort labels by their incidences at each rank from
two upward and then by total incidence. Minimize the family mask over
permutations within identical signatures. A family mask has bit $x$
set precisely when the set encoded by $x$ is present.

Discard sections missing a singleton. Initially $L=\varnothing$ and
$H$ consists of the members of $A$ whose complements are absent from
$A$. Maintain $L\subseteq B\subseteq H$. Branch on the greatest mask
in $H\setminus L$, excluding it from $H$ or including all its subsets
in $L$. It is inclusion-maximal among undecided sets, and $L,H$ remain
downsets. At each node use the following tests.
\begin{itemize}
\item Reject if fewer than $s_i(A)$ faces of $H$ avoid $i$ for any $i$.
\item Let $T$ consist of the labels $i$ avoided by at most $s_i(A)$
faces of $L$. Every nonroot tie must be in $T$. Reject if
$[6]\setminus T\notin A$ or $T\in L$. The first test follows from
$2^U\subseteq\F$, the second from $S\notin\F$.
\end{itemize}
At equality $L=H$, the nonroot ties are exactly $T$. Apply the maximal
pack test by starting with the empty union and successively adjoining
each maximal face to all previously attainable unions disjoint from it.
Forget the root and identify isomorphic survivors. The executable proof
in \texttt{seven/verify.py} gives the following counts.
\begin{center}\small
\begin{tabular}{lr}
\toprule
Stage & Count\\
\midrule
Six-label sections up to relabeling & $16\,353$\\
Nodes in the link search & $52\,413\,157$\\
Leaves passing the root and tie tests & $817\,563$\\
Leaves surviving the maximal pack test & $24\,301$\\
Distinct families up to relabeling & $4\,074$\\
\midrule
Rational pack covers & $4\,057$\\
Positive semidefinite dual slacks & $17$\\
\bottomrule
\end{tabular}
\end{center}

For the first kind of certificate the checker verifies nonnegative
rational pack weights of total at most $t$ covering each vertex to
weight at least one. For feasible Gram rows $v_F$, take a unit vector
$h$ along their sum, unless that sum is zero. Set
$g_F=|\langle h,v_F\rangle|^2/\|v_F\|^2$, taking zero for a zero row.
Bessel's inequality gives $\sum_{F\in C}g_F\le1$ on every pack $C$.
Thus $\|\sum_Fv_F\|^2\le\sum_Fg_F\le t$ by Cauchy--Schwarz and the
cover. For the second kind, the checker reconstructs $tI-J+Y$ with
$Y$ supported on disjoint pairs and verifies positive semidefiniteness
by fraction-free symmetric elimination. A zero pivot requires its entire
remaining column to vanish. Pairing with $W$ gives the claimed bound.

The verifier regenerates both the sections and the surviving families.
It checks equality of the set of canonical survivors and the set of
verified certificates.
This excludes every possible reduced gap.
\end{proof}

\paragraph{Why the dual slacks matter.}
Consider the cutoff at size three on seven points, discussed in
\cite[Section~5]{eff}. The largest star has size 22. Give the
singletons, pairs and triples weights $0,1/4,1/2$, respectively.
A pack contains at most two triples. With zero, one or two triples
it has at most three, two or zero pairs, so its weight is at most
one. The total weight is $21/4+35/2=91/4>22$. Thus no fractional
pack cover of cost 22 exists. This family is among the 17 dual cases.

\paragraph{The eight-point question.}
The supplement \cite{proofs} shows that a gap on eight points would
yield one with at least four tied largest stars. It also rules out
every choice of triples above a complete set of pairs when there
are no larger faces. These restrictions leave the general eight-point
case open.

\section{Complete lower layers at every density below one}\label{sec:density}

A full copy of the 22-point cube contributes exactly its star size to
the projection bound. We can therefore use full cubes to supply all
the lower layers and obtain a strict gain from the last layer alone.

\begin{theorem}\label{thm:near}
For integers $1\le r\le n-22$ there is a downset $\F$ on $[n]$ with
\[
 \{F\subseteq[n]: |F|\le r\}\subseteq\F
 \subseteq\{F\subseteq[n]: |F|\le r+21\}
\]
and a rational certificate of rank at most $40$ for
\[
 \vartheta'(G_+(\F))>t(\F)+\frac{23}{100}\binom{n-22}{r}.
\]
In particular, $r=\lfloor\alpha n\rfloor$ works for every fixed
$0<\alpha<1$ and all sufficiently large $n$.
\end{theorem}

\begin{proof}
Let $\D$ be the family on $U$ from Section~\ref{sec:short}, with
$|U|=22$, $m=|\D|=1\,303\,170$ and $t=t(\D)=520\,513$.
Use its 24 projection coordinates on every subset $A$ of $U$.
Write $x_A=P_{L_A}h$ and $p(A)=\|x_A\|_w^2/H_0$.
Since $V(Z\setminus B)=Z\setminus V(B)$, complementary sets have
complementary active coordinates. Their old ranks sum to 16.
Thus \eqref{eq:spaces} gives $L_{U\setminus A}=L_A^\perp$,
using $(E_A\cap\mathbf d^\perp)^\perp=E_A^\perp+\mathbb R\mathbf d$
for the low rows. Consequently
\[
 p(A)+p(U\setminus A)=1,\qquad
 \sum_{A\subseteq U}p(A)=2^{21},\qquad
 \sum_{A\in\D}p(A)>t+0.2366 .
\]
The last estimate is the calculation in Section~\ref{sec:short}.

\paragraph{The layers and stars.}
Let $R=[n]\setminus U$, $N=|R|$ and $C=\binom Nr$.
For $A\subseteq U$, $B\subseteq R$, put
\[
 A\cup B\in\F\quad\Longleftrightarrow\quad
 |B|<r\quad\text{or}\quad (|B|=r\ \text{and}\ A\in\D).
\]
This is hereditary. A set of size at most $r$ with $|B|=r$ has
$A=\varnothing\in\D$. The two cases give maximum sizes $r+21$
and $r+18$, since $\D$ has maximum face size 18.

Put $M_j(b)=\sum_{i=0}^j\binom bi$, zero for $j<0$.
The largest star among the points of $U$ has size
$S=2^{21}M_{r-1}(N)+tC$, and each of the 16 old stars has size
$s=S-3C$. A point of $R$ has star size
$S_R=2^{22}M_{r-2}(N-1)+m\binom{N-1}{r-1}$. Pascal's identity gives
\[
 S-S_R=(2^{21}-m)\binom{N-1}{r-1}+tC>0 .
\]
Thus $t(\F)=S$. Use the row $x_A$ at $A\cup B$ independently of $B$.
Disjoint faces still have orthogonal rows. Their Gram matrix $G$
has normalized trace
\[
 X=\frac{\tr G}{H_0}=2^{21}M_{r-1}(N)+C\sum_{A\in\D}p(A)
 > S+0.2366C .
\]

\paragraph{Signs on the full cube.}
We show that weight $1/150$ on each old membership coordinate
still suffices for every pair of subsets of $U$.
Write $i$ for the old rank, $B_0$ for the special part and
$a=16/1170$. A low row with $B_0=\varnothing$ vanishes.
Otherwise the numerator of its active mean is $i/15-1/2$ for
$|B_0|=1,2,3$ and $i/15-1$ for $|B_0|=4$, both negative.
Low and middle rows therefore have weak signs $+,-,+$ on the three
blocks.

For a high row put $u=16-i$. Its off-support constant $c$ is a
weighted mean bounded below by $-100/49$. If $B_0\ne Z$, its numerator
is $u/15-1$ for $B_0=\varnothing$ and $u/15-1/2$ otherwise, so $c<0$.
If $B_0=Z$, then $c=a$ or the support is full and we take $c=0$.
Subtracting $c\mathbf d$ thus gives the same signs $+,-,+$ and
preserves products with low rows.

It remains to compare two rows of old ranks $i,k\ge8$, taking $c=0$
on middle rows. In the special blocks, products on jointly active or
jointly inactive coordinates are nonnegative. For special parts
$B_0,B_1$ the coordinates active only in the first row contribute
\[
 c_1\bigl(-|B_0\setminus B_1|/2+
             |V(B_0)\setminus V(B_1)|/4\bigr)\ge0 ,
\]
where $c_1$ is the second row's constant. Indeed $V$ is monotone,
and adding one point activates at most two extra coordinates.
If $B_1=Z$ the expression vanishes. The reverse direction is identical.

For $u>0$ on a high row, $c^-=\max(0,-c)$ is largest at
$B_0=\varnothing$. For $0<|B_0|<4$ its numerator $1/2-u/15$
is at most half of $1-u/15$, while its denominator is at least
$78u/16+49/200>(78u/16+1)/2$.
Thus $uc^-\le(i-8)/9$ by Section~\ref{sec:short}, also for $u=0$
and for middle rows. Each negative old product has magnitude at most
$a c^-$ before weighting, charged to the row with the negative entry.
With old overlap $\ell\ge i+k-16$, the old contribution is at least
\[
 \frac{78}{16}a\left(a\ell-\frac{i+k-16}{9}\right)
 \ge\frac{\ell}{15}(a-1/9)\ge-\ell/150 .
\]
This proves the required sign bound.

\paragraph{The score.}
The corrected Gram matrix $W$ is rational, positive semidefinite,
entrywise nonnegative and zero on disjoint pairs. Its rank is at most
$24+16$. Put $q=16/(150H_0)$. By \eqref{eq:handle},
$\langle J,G\rangle\ge H_0X^2$. Since $s=S-3C<X$ and $H_0>54$,
\[
 \frac{\langle J,W\rangle}{\tr W}-S
 \ge\frac{X(X-S)-3Cqs}{X+qs}
 > C\,\frac{0.2366-3q}{1+q}>0.23C .
\]
Normalizing $W$ gives the certificate.
\end{proof}

\begin{corollary}\label{cor:almostfull}
For every $n\ge22$ a downset on $[n]$ containing all sets through
size $n-19$ omits just $1\,303\,170$ sets and admits a rational
$\vartheta'$ certificate of rank at most $40$ with excess $>0.23$.
\end{corollary}
\begin{proof}
Remove from $2^{[n]}$ the sets $[n]\setminus A$ for $A\in\D$.
They form an upset and have size at least $n-18$. Put $b=2^{n-1}-m$.
Each star on $U$ now has its size in $\D$ plus $b$, and every
other star has size $b$. Using rows $x_{F\cap U}$, complementary
projection values sum to one. Hence
$X=2^{n-1}-\sum_{A\in\D}(1-p(A))=b+\sum_{A\in\D}p(A)$.
The same sign and score estimates apply with $S=b+t$ and $C=1$.
\end{proof}

\begin{proposition}[Positive singleton rows]\label{prop:single}
If $k$ singleton rows of a strict certificate have positive diagonal,
its rank is at least $k+1$. For the families in
Theorem~\ref{thm:near} and Corollary~\ref{cor:almostfull}, the minimum rank of a strict certificate with
positive diagonal on every nonempty face lies between $n+1$ and
$n+24$, also under entrywise nonnegativity.
\end{proposition}
\begin{proof}
The nonzero singleton vectors are mutually orthogonal. In their
normalized directions $e_i$, write
$v_F=\sum_i a_{Fi}e_i+z_F$ with $z_F$ orthogonal to those directions.
Disjointness forces $a_{Fi}=0$ for $i\notin F$. If the trace is one
and $R=\sum_F\|z_F\|^2$, Cauchy--Schwarz on each star gives
\[
 \left\|\sum_Fv_F\right\|^2\le t(1-R)+|\F|R .
\]
Strictness requires $R>0$, proving the lower bound.

In both constructions the certificate already contains incidence
coordinates on the 16 old points. Add a sufficiently small positive
rational multiple of the incidence Gram for the other $n-16$ points
and normalize. Every nonempty face now has positive diagonal.
Disjoint zeros and nonnegativity persist, and continuity preserves
the strict gap. The rank is at most $40+(n-16)=n+24$.
\end{proof}

\paragraph{Open questions.}
What are the least ground sizes $n_H$ and $n_+$, and do they coincide?
For the dense examples, how small can the constant 21 in
Theorem~\ref{thm:near} be made while keeping the certificate rank
bounded independently of $r$ and $n$? The positive-diagonal requirement
above explains why any such uniform rank bound must allow zero rows.

\section{Verification and provenance}\label{sec:verification}
\paragraph{Reproducibility.}
The versioned archive \cite{proofs} contains the technical supplement,
all finite certificate data and the verification programs. In its
\texttt{paper/v2/verification} directory run
\texttt{python run\_all.py} with Python 3.10 or later. Only the
standard library is needed. All decisive comparisons use integers
or rational numbers. In particular, \texttt{check\_full\_cube.py}
also checks the full-cube sign argument on all $37\,128$ unordered
pairs of old ranks and special masks, including equal types.
The proofs for unbounded $n$ are mathematical arguments.

\paragraph{Formal verification.}
Lean 4.19.0 with Mathlib 4.19.0 verifies the signed example in
Section~\ref{sec:signed}. The
\href{https://github.com/Hatsuwr/spectral-chvatal-counterexample/tree/12284e6d1be2690ceae2e84e4041e7642d08c6b4/lean}{formal proof} checks heredity, the count of $816\,274$ faces,
the attained largest star of $342\,601$, and the rational trace-one
certificate on the nonempty faces, including real positive semidefiniteness,
disjoint zeros and the strict gap. It also proves directly that every
admissible weighted Hoffman matrix on all faces, including the looped
empty face, gives a bound greater than $342\,601.27$.

The \href{https://hexagonmath.org/2612.00756v1}{first version}
gave a 92-point example and two 89-point examples. The supplement
retains their product construction. The earlier Lean proofs check
the 92-point and 89-point split-tag families and their nonnegative
certificates. The \href{https://github.com/Hatsuwr/spectral-chvatal-counterexample/actions/runs/49204058575}{public build} checks all four entry
theorems at commit \texttt{12284e6d1be2}. The separate nonnegative
example in Section~\ref{sec:positive}, the 89-point cycle, the
exclusions and the density results are outside these formal statements.

\paragraph{Contributions.}
David LaPierre directed the investigation on Nousphere. ChatGPT-based
agents and Google Gemini agents contributed constructions,
proofs, checks, formalizations and manuscript text. The project notes in
\cite{proofs} detail these contributions. This revision adapts the
original paper and project notes by David LaPierre (Hatsuwr) and
contributors under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The text was primarily AI-generated. Human review of the project is
partial. The new results have undergone AI-assisted review.

\appendix
\section{Equal stars on 36 points}\label{app:balance}
The next example uses no virtual coordinates. It illustrates the
zero cost of incidence correction in Proposition~\ref{prop:repair}.
Split 36 points into 14 old and 22 cyclic tag points. For each old
rank $i$, include all tags below the indicated cap and, at the cap,
initial segments of the indicated numbers of orbits of each length.
\begin{center}\small
\begin{tabular}{rrrr}
\toprule
Old rank & Cap & Length 22 & Length 11\\
\midrule
0--1 &12&20687&3\\
2--3 &12&20687&1\\
4--6 &12&20687&0\\
7--12&8&13735&1\\
13--14&8&13735&0\\
\bottomrule
\end{tabular}
\end{center}
The lists decrease by inclusion. At either cap $b$, short words are
exactly doubles of eleven-bit words and give $\binom{11}{b/2}/11$
short orbits. The remaining $\binom{22}b-\binom{11}{b/2}$ words
give full orbits. These counts suffice. Let $m_{ij}$ be $\binom{14}i$
times the number of accepted tags of rank $j$ at rank $i$.
Transitivity on each block gives
\[
 \sum m_{ij}=24\,586\,862\,915,\qquad
 \sum m_{ij}i/14=\sum m_{ij}j/22=10\,300\,981\,212=t .
\]

Set $w=146431/10000$. In \eqref{eq:spaces} use $v=14$, $f=5$,
metric entries $(w/14,1/22)$ and handle $(1239797/10^6,-w)$
on the two blocks. Append old membership coordinates of weight
$\rho=151w(1+w)/5000$. For a row of type $(i,j)$ write $a_g,b_g$
for its on- and off-support values in block $g$ before correction.
Set $k=(i,j)$, $N=(14,22)$ and let $w_g$ denote the two metric
entries. Compute $T$ from the projection table and put
\[
 J_0=\sum_{g=1}^2\frac{w_g}{N_g}
 \left(\sum_{i,j}m_{ij}\bigl[k_ga_g+(N_g-k_g)b_g\bigr]\right)^2 .
\]
Each column sum is constant within its block. Thus the two comparisons
\[
       T/H_0>t+20,\qquad
       \frac{J_0+14\rho t^2}{T+14\rho t}>t+14
\]
are respectively the projection bound and the actual corrected score.
For the sign test, the coefficient of the block overlap for two rows
is $w_g(a_g-b_g)(a'_g-b'_g)$, increased by $\rho$ in the old block.
Check the smaller endpoint value on the interval in
Section~\ref{sec:positive}. There are 145 types with nonzero projected
row, hence $21\,025$ ordered comparisons. All pass in
\texttt{check\_projections.py}. A zero projected row pairs
nonnegatively after incidence correction. Thus $\vartheta'>t+14$ even with all stars equal.

\end{document}